\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tabularx,microtype,graphicx,placeins}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\dd}{\,\mathrm d}
\title{Local readout of oriented charge correlations in a reaction--diffusion field}
\author{Rongzhen Dai\\\small Independent Researcher, Yangzhou, Jiangsu, China\\\small \href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}\\\small ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}}
\date{}
\newcommand{\mainref}[1]{\ref{#1}}
\begin{document}
\maketitle
\begin{abstract}
Local charge means can conceal correlations in a nonequilibrium preparation. We study a three-state reaction--diffusion field on even periodic chains of length $L\ge8$. A constrained three-site ensemble has identical total charge, one-site distributions, ordinary charge second moments and full occupancy-pattern laws, yet leaves one independent orientation parameter undetermined. A two-site charge--occupation statistic measures this parameter. We classify the ensemble completely and calculate how the non-gradient part of the microscopic charge current converts its orientation into a local mean-charge response. At the initially empty site next to the hidden region, the initial second time derivative is proportional to $D(2D-G_a)$, where $D$ and $G_a$ are the hopping and annihilation rates. Reflection makes the entire central charge history independent of the preparation parameter. For a single admissible hopping defect, we combine the modified local response with an ordered-propagation bound on the central path law. For each fixed admissible defect, whenever the edge mean has a nonzero initial second derivative, an edge snapshot at sufficiently small positive time $T$ gives strictly larger pairwise total-variation separation than the central history over the same interval $[0,T]$. On a ten-site ring at nominal time $t=0.7$, an integer uniformization calculation also establishes this ordering over explicit common-rate and defect ranges. The results connect an unresolved initial correlation to the current that reads it and to the spatial dependence of local information recovery.
\end{abstract}

\section{Introduction}
\label{sec:intro}
In a reaction--diffusion system, charge and occupancy describe different aspects of a preparation. Even complete knowledge of the occupied-site pattern, every single-site charge distribution and the ordinary charge second moments can leave the orientation of unlike charges unresolved. Whether that orientation affects a later local mean depends on the microscopic current. We ask which missing correlation can be inferred from repeated preparations using a single-site charge readout, and how the answer changes with the sensor's position.

The relevant mechanism is the non-gradient part of the charge current. We use a three-state lattice field with vacancy hopping, opposite-charge annihilation and creation, and a symmetric local reservoir. Its bond dynamics specialize the two-species exclusion model studied by Sasada~\cite{sasada2010}. For equal hopping rates $D$ and no direct exchange of opposite charges, the current is a linear charge gradient at $G_a=2D$, where $G_a$ is the annihilation rate. Away from that balance, the current also depends on the orientation of neighboring unlike-charge pairs. This connects the problem to reaction--diffusion moment hierarchies and conditions for autonomous one-point equations~\cite{aghamohammadi2000,schutz1995,khorrami2004}. The influence of correlated initial pairs on reaction kinetics is also established~\cite{lindenberg1994}. Our question fixes the common charge and occupancy information first, then asks exactly which remaining correlation changes a prescribed local response.

We resolve this question in a constrained preparation with one positive charge, one negative charge and one vacancy on three hidden sites of an even ring. The compatible distributions form a one-parameter family. The parameter measures a two-site charge--occupation orientation that the prescribed records leave undetermined. Its contribution to the current first changes the mean charge at the hidden boundary; hopping then produces a second-order response at the neighboring visible site. The initial second derivative is $D(2D-G_a)S_\tau$, where $S_\tau$ is the unresolved orientation. The preparation therefore isolates a specific route by which a correlation not fixed by the prescribed charge moments enters a local mean.

Sensor position introduces a second effect. Reflection exchanges the two extremal preparations while fixing a central site, making that site's entire charge history independent of the preparation parameter. For either extremal preparation, the neighboring visible site exhibits a nonzero mean-charge response at sufficiently small positive times when $D(2D-G_a)\ne0$. We then change the hopping rate on one bond and compute the modified response. In a coupling of two reflected defect configurations, a difference can reach the central sensor only after a defect event followed by an ordered sequence of local updates. The route lengths give a bound on the complete central path law. Whenever the edge mean has a nonzero initial second derivative under a fixed admissible defect, an edge snapshot at sufficiently small $T>0$ has strictly larger pairwise total-variation separation than the central history over $[0,T]$. An integer uniformization calculation gives a separate finite-time example on ten sites at $t=0.7$.

The observation and coupling principles have established precedents. Equality of observation laws is a standard criterion for Markov observability~\cite{vanhandel2009}. A four-state example of Confortola and Fuhrman~\cite{confortola2013} already has an uninformative observation history; Section~\ref{sec:prior} gives its direct cross-channel comparison and identifies the additional content of the charge model. Distributional observability and the role of symmetry in sensor placement have been studied in stochastic and deterministic systems~\cite{massiani2024,whalen2015,mesbahi2021}. Our proofs use shared reaction clocks~\cite{anderson2012}, with related finite-chain comparison and local-trajectory methods developed in Refs.~\cite{spork2025,ganguly2024}.

The resulting benchmark diagnoses an inadequate description of the initial state: a prediction based only on the matched records assigns the same edge response to both extremal preparations, whereas the full dynamics gives opposite short-time means when $D(2D-G_a)\ne0$. Adding the oriented pair expectation resolves this ambiguity within the classified family. The defect comparison then identifies a time window in which the nearby snapshot distinguishes the preparations more strongly than the central history. Sections~\ref{sec:family}--\ref{sec:finitetime} develop these results; the appendices give the local remainder, propagation and integer-arithmetic proofs. Sampling and calibration consequences are collected in Online Resource~1.

\section{The stochastic field and its initial information}
\label{sec:model}
We introduce the preparation on a ten-site ring and extend the analysis to every even ring $L=2m\ge8$ in Proposition~\ref{prop:even}. The finite-time calculation in Section~\ref{sec:finitetime} then specializes to $L=10$.

Let $\Lambda=\mathbb Z/10\mathbb Z$, with sites $0,\ldots,9$, and let $x=(q_i)_{i\in\Lambda}\in\mathcal X=\{-1,0,1\}^{\Lambda}$. Zero is a vacancy and $\pm1$ are the two charge signs. Time and charge use the model's fixed nominal units. All events and their rates are specified in Table~\ref{tab:events}.
\begin{table}[htbp]
\centering
\caption{Microscopic events on an unordered neighboring bond or one site. Here $s\in\{-1,+1\}$. Each displayed allowed transition has the stated rate.}
\label{tab:events}
\begin{tabular}{lll}
\toprule
Event & Update & Rate\\
\midrule
Vacancy hop & $(s,0)\to(0,s)$, $(0,s)\to(s,0)$ & $D$ each\\
Pair annihilation & $(+1,-1)\to(0,0)$, $(-1,+1)\to(0,0)$ & $G_a$ each\\
Pair creation & $(0,0)\to(+1,-1)$, $(0,0)\to(-1,+1)$ & $G_c$ each\\
Reservoir raising & $-1\to0$, $0\to+1$ & $g$ each\\
Reservoir lowering & $+1\to0$, $0\to-1$ & $g$ each\\
\bottomrule
\end{tabular}
\end{table}
\begin{samepage}
For spatially uniform nonnegative rates, the backward generator and semigroup are
\begin{equation}
 B_\theta f(x)=\sum_{e\text{ allowed at }x}w_e(\theta)[f(T_ex)-f(x)],
 \qquad P_t^\theta=\exp(tB_\theta),\qquad\theta=(D,G_a,G_c,g).
 \label{eq:generator}
\end{equation}
\end{samepage}
Here $e$ indexes an allowed event in Table~\ref{tab:events} at its bond or
site, $T_e$ applies that update, and $w_e(\theta)$ is its rate.
$X_t$ denotes the configuration process. The backward generator
$B_\theta$ acts on an observable $f$ by summing its rate-weighted changes.
The semigroup gives
$(P_t^\theta f)(x)=\E[f(X_t)\mid X_0=x]$.
For an initial distribution $\nu$, we write
$\nu P_t^\theta f=\E_\nu[f(X_t)]$ for its population expectation.
The reservoir's raising and lowering rates are equal. The nominal vector is
\begin{equation}
 \theta_0=(1,1,1/2,3/5).
 \label{eq:nominal}
\end{equation}
The choice $D_0=1$ fixes the time unit. The rates $G_{a,0}=2G_{c,0}=D_0$ put hopping, annihilation and total pair creation on the same nominal scale, while $g_0=3D_0/5$ keeps reservoir exchange active on that scale. These rational rates give a concrete non-gradient benchmark for the finite-time calculation.

Bond events preserve $Q=\sum_iq_i$; reservoir events need not. The occupied-site count is $\Psi=\sum_iq_i^2$. The initial ensemble below has $Q=0$ and $\Psi=2$; subsequent evolution takes place on the full state space.

The visible record is $(q_7,q_8,q_9,q_0,q_1,q_2,q_3)$. Define
\begin{equation}
 \kappa(x)=((q_7,q_8,q_9,q_0,q_1,q_2,q_3),Q(x),\Psi(x)).
 \label{eq:kappa}
\end{equation}
Every admissible preparation is supported on $\kappa^{-1}((0,0,0,0,0,0,0),0,2)$. Thus exactly one positive and one negative charge occupy the hidden sites $4,5,6$. Write $e_{ab}$ for the configuration with $q_a=+1$, $q_b=-1$ and all other sites zero, and define
\begin{align}
 \nu_+&=\tfrac13(\delta_{e_{45}}+\delta_{e_{56}}+\delta_{e_{64}}),\notag\\
 \nu_-&=\tfrac13(\delta_{e_{65}}+\delta_{e_{54}}+\delta_{e_{46}}).
 \label{eq:endpoints}
\end{align}
Here $\delta_x$ is the point mass at configuration $x$. The two distributions are cyclic and reverse-cyclic arrangements of the same charges and vacancy. In addition to the exact record, the specified one-site marginals are
\begin{equation}
 \Prob(q_i=s)=1/3\quad(i=4,5,6;\ s=-1,0,+1).
 \label{eq:marginals}
\end{equation}
The visible charges, $Q$ and $\Psi$ are fixed in each preparation, while Eq.~\eqref{eq:marginals} specifies a population law across preparations. We use ordinary charge second moments to mean $\E[q_iq_j]$, including $i=j$.

Three hidden sites are minimal within the fixed $Q=0$, $\Psi=2$ matching strategy: with two hidden sites, the probabilities of the two orders of $(+1,-1)$ are fixed by one site's marginal.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.91\linewidth]{sensor_geometry.pdf}
\caption{Ten-site preparation and sensor locations. The seven visible sites start with charge zero. Hidden sites $4,5,6$ contain one positive charge, one negative charge and one vacancy. Each listed hidden triple has probability $1/3$ within its extremal preparation. The two sources match the specified initial record and every single-site distribution. Site $0$, at the center of the visible arc, is invariant under the reflection interchanging the sources; site $3$ lies next to the hidden triple.}
\label{fig:geometry}
\end{figure}
\FloatBarrier

\section{Compatible preparations and the missing correlation}
\label{sec:family}
For neighboring charge values $u,v\in\{-1,0,1\}$, define
\begin{equation}
 \sigma(u,v)=\mathbf1_{(u,v)=(+1,-1)}-\mathbf1_{(u,v)=(-1,+1)}
            =\tfrac12(uv^2-u^2v).
 \label{eq:sigma}
\end{equation}
This statistic is the signed imbalance between the two orientations of an adjacent opposite-charge pair. Writing occupancy as $n_i=q_i^2$, it is a two-site charge--occupation correlation, $\sigma(q_i,q_j)=(q_in_j-n_iq_j)/2$. Set $S_\nu=\E_\nu\sigma(q_4,q_5)$.

\begin{theorem}[Compatible preparations and central-path equality]
\label{thm:family}
Under Eqs.~\eqref{eq:kappa}--\eqref{eq:marginals}:
\begin{enumerate}
\item Every allowed preparation is uniquely of the form
\begin{equation}
 \nu_\tau=(1-\tau)\nu_++\tau\nu_-,\qquad0\le\tau\le1.
 \label{eq:family}
\end{equation}
All its ordinary charge second moments and its complete occupation-pattern law are independent of $\tau$.
\item For the known generator~\eqref{eq:generator}, the whole central-charge path $(q_0(X_s))_{s\ge0}$ has the same law for every $\tau$.
\item The one extra population expectation
\begin{equation}
 S_\tau=(1-2\tau)/3,\qquad\tau=(1-3S_\tau)/2
 \label{eq:S}
\end{equation}
identifies the entire preparation. Within this classified family, it determines every future observable law under the known generator.
\end{enumerate}
If $D>0$ and $G_a\ne2D$, the specified information without an additional statistic is insufficient even to predict the mean charge at visible site $3$ at sufficiently small positive times.
\end{theorem}
\begin{proof}
The exact record restricts the hidden triple to the six permutations of $(+1,-1,0)$. Order them as $(e_{45},e_{56},e_{64},e_{65},e_{54},e_{46})$, with weights $z_1,\ldots,z_6$. The positive and negative marginal equations have rank five and give
\[
 (z_1,z_2,z_3,z_4,z_5,z_6)=(1/3-\rho,1/3-\rho,1/3-\rho,\rho,\rho,\rho).
\]
Nonnegativity is equivalent to $0\le\rho\le1/3$. Taking $\tau=3\rho$ proves completeness, including normalization. Appendix~\ref{app:classification} gives the equations directly.

In every member each hidden site is empty with probability $1/3$, so each of the three possible occupation patterns has probability $1/3$. For different hidden sites $i,j$, $\E q_iq_j=-1/3$, and $\E q_i^2=2/3$. All moments involving a visible charge vanish. Thus the one-site marginals determine all these quantities on the six-state support.

Reflection $(Rx)_i=q_{-i\bmod10}$ maps $\nu_+$ to $\nu_-$. It commutes with every event and rate and leaves $q_0$ unchanged. Reflecting a whole trajectory proves equality of the two extremal-preparation central-path laws. Linearity in the initial distribution proves equality for all $\tau$.

In the six-state order, $\sigma(q_4,q_5)$ takes values $(1,0,0,0,-1,0)$. This yields Eq.~\eqref{eq:S} and all six weights. Known Markov evolution then determines all future laws. The final insufficiency assertion follows from the nonzero, $\tau$-dependent second derivative in Proposition~\ref{prop:curvature}.
\end{proof}

The expectation $S_\tau$ resolves the preparation ambiguity. It can be obtained from the hidden bond $(4,5)$ or, using the response derived next, from repeated charge readings at the visible edge. The latter route requires the response gain for the actual dynamics.

\section{Non-gradient current and local charge readout}
\label{sec:response}
The sensor now measures $q_3\in[-1,1]$, at the visible edge next to hidden site $4$. This location differs from the central sensor. Let
\begin{equation}
 m_\tau(t)=\nu_\tau P_t^\theta q_3,\qquad m_+(t)=\nu_+P_t^\theta q_3.
 \label{eq:mean}
\end{equation}
\begin{proposition}[Local mean response and closure]
\label{prop:curvature}
For the event rules in Table~\ref{tab:events},
\begin{align}
 m_\tau(t)&=(1-2\tau)m_+(t),\notag\\
 m_\tau(0)&=m_\tau'(0)=0,\qquad
 m_\tau''(0)=D(2D-G_a)S_\tau.
 \label{eq:curvature}
\end{align}
In particular, at nominal rates $m_\pm(t)=\pm t^2/6+O(t^3)$. For spatially uniform dynamics with $G_a=2D$, all site mean charges remain zero for every preparation in this family and all times. Every common closed affine equation for the mean-charge vector gives identical mean histories for the two preparations, because their initial mean vectors coincide.
\end{proposition}
\begin{proof}
The right-directed charge current and generator of one charge are
\begin{align}
 J(u,v)&=D(u-v)+(G_a-2D)\sigma(u,v),\notag\\
 B_\theta q_i&=J(q_{i-1},q_i)-J(q_i,q_{i+1})-gq_i.
 \label{eq:current}
\end{align}
The preparations have the same initial one-site means, but their oriented hidden charge--occupation correlations give different mean currents and hence different initial change rates at hidden site $4$. Hopping couples this hidden-edge change to visible site $3$, so its common zero value and first derivative can be followed by different second derivatives. The correlation-dependent current term vanishes at $G_a=2D$; the calculation below applies the full generator before evaluating it on the initial support.

Pair creation has zero signed current after summing its two orientations. These identities specialize the current and gradient criterion of the two-species model~\cite{sasada2010}. They hold configuration by configuration; the preparation constraints allow us to isolate the contribution of the orientation term.

Initially $q_2=q_3=0$, so $Bq_3=Dq_4$ on the six prepared states and its expectation is zero. Applying $B$ to the full state function, rather than extending this restricted identity away from the support, gives
\[
 \nu_+Bq_4=(2D-G_a)/3,\qquad
 \nu_+B\sigma(q_2,q_3)=\nu_+B\sigma(q_3,q_4)=0.
\]
The vanishing terms follow by cancellation of the two pair-creation orientations and the symmetric reservoir transitions, together with the matched $q_4$ marginal. Hence $\nu_+B^2q_3=D(2D-G_a)/3$. A charge-sign reversal maps $\nu_+$ to $\nu_-$ and commutes with this symmetric generator. Since $q_3$ changes sign, their means are opposite for all times. Linearity proves Eq.~\eqref{eq:curvature} for the whole family.

At $G_a=2D$, Eq.~\eqref{eq:current} closes as
\[
 \frac{\dd}{\dd t}\E q_i=D(\E q_{i-1}-2\E q_i+\E q_{i+1})-g\E q_i.
\]
Its initial means are all zero.
\end{proof}

The rate difference $2D-G_a$ measures the competition between hopping and annihilation in the charge current; it can be nonzero even at $G_a=0$. The comparison above concerns a closed equation for the site means. The finite-state master equation remains linear in the full probability distribution. A measured second derivative determines the product $D(2D-G_a)S_\tau$, so separating a rate from the preparation requires calibration of the other factor.

\begin{proposition}[Even-ring family]
\label{prop:even}
Let $L=2m\ge8$, use the same spatially uniform event rules on $\mathbb Z/L\mathbb Z$, and place the three hidden sites at $i_-=m-1$, $i_0=m$, $i_+=m+1$. All other sites start at zero; each preparation has $Q=0$, $\Psi=2$, and each hidden-site marginal is uniform on $\{-1,0,1\}$. Define
\[
 \nu_+^{(L)}=\tfrac13(\delta_{e_{i_-i_0}}+\delta_{e_{i_0i_+}}+\delta_{e_{i_+i_-}}),\qquad
 \nu_-^{(L)}=\tfrac13(\delta_{e_{i_0i_-}}+\delta_{e_{i_+i_0}}+\delta_{e_{i_-i_+}}).
\]
The complete preparation class is $(1-\tau)\nu_+^{(L)}+\tau\nu_-^{(L)}$, $0\le\tau\le1$, with the same ordinary second moments and occupation-pattern law. The entire $q_0$ path has a common law throughout this class. At the visible edge $j=m-2$, set $m_\tau^{(L)}(t)=\nu_\tau^{(L)}P_t^\theta q_j$ and $S_\tau=\E_{\nu_\tau^{(L)}}\sigma(q_{i_-},q_{i_0})$. Then
\begin{align}
 S_\tau&=(1-2\tau)/3,\qquad
 m_\tau^{(L)}(t)=(1-2\tau)m_+^{(L)}(t),\notag\\
 (m_\tau^{(L)})'(0)&=m_\tau^{(L)}(0)=0,\qquad
 (m_\tau^{(L)})''(0)=D(2D-G_a)S_\tau.
 \label{eq:even}
\end{align}
The seven-site polynomial $B_\theta^3q_j$ is identical, after relabeling, to that in the ten-site case. Consequently the exact nominal norm, coefficient bound $C_3(r)$, and local observation windows in Appendix~\ref{app:local} apply to each $L\ge8$ in this family. Longer-time response gains may depend on $L$.
\end{proposition}
\begin{proof}
The hidden triple still has exactly six permutations of $(+1,-1,0)$. Relabeling $4,5,6$ as $i_-,i_0,i_+$ gives the same marginal equations and nonnegative one-dimensional solution as in Theorem~\ref{thm:family}. Reflection $i\mapsto-i\pmod L$ fixes $0,m$, exchanges $i_-,i_+$, maps $\nu_+^{(L)}$ to $\nu_-^{(L)}$, and commutes with the uniform generator. It proves the central-path identity. Charge conjugation gives the all-time edge-mean identity. The five-site function $B_\theta^2q_j$ has the same prepared local distribution as before, proving the second-derivative formula.

Each generator action expands contiguous support by at most one site on each side. The third action therefore uses seven distinct sites for $L\ge8$. Every event meeting the previous five-site support has the same local update and rate as on the ten-site ring; all remaining events leave that function unchanged. Thus the polynomial, including every rate-perturbation coefficient, agrees term by term. Every seven-site pattern extends to a full state for each such $L$, so its maximum absolute value and coefficient triangle bound agree as well. Markov contraction and the same second derivative give the common local-time bounds.
\end{proof}

\begin{proposition}[Information retained by a single edge readout]
\label{prop:edgeTV}
Fix the generator, ring size and time in Proposition~\ref{prop:even}. Let $P_\tau$ be the law of $Y=q_{m-2}(X_t)\in\{-1,0,1\}$, and put
\[
 g_E(t)=m_+^{(L)}(t)=\E_{\nu_+^{(L)}}Y,\qquad p_E(t)=\E_{\nu_+^{(L)}}Y^2,\qquad \chi=1-2\tau.
\]
Then $0\le p_E(t)\le1$, $|g_E(t)|\le p_E(t)$, and
\begin{align}
 P_\tau(+1)&=[p_E(t)+g_E(t)\chi]/2,\notag\\
 P_\tau(-1)&=[p_E(t)-g_E(t)\chi]/2,\qquad P_\tau(0)=1-p_E(t),\notag\\
 \|P_\tau-P_{\tau'}\|_{\rm TV}&=|g_E(t)|\,|\tau-\tau'|.
 \label{eq:edgeTV}
\end{align}
Here total variation is half the $L^1$ distance. The single-time distribution identifies the preparation parameter exactly when $g_E(t)\ne0$. The initial preparation distance is $|\tau-\tau'|$, so $|g_E(t)|$ is the fraction of initial pairwise TV separation retained by this readout.
\end{proposition}
\begin{proof}
Charge conjugation interchanges the extremal preparations, reverses $Y$ and preserves $Y^2$. Mixing the two preparations therefore gives $\E_{\nu_\tau}Y=g_E(t)\chi$ and $\E_{\nu_\tau}Y^2=p_E(t)$. These moments determine the three displayed probabilities. Their differences at $\tau,\tau'$ are $-g_E(t)(\tau-\tau')$, $g_E(t)(\tau-\tau')$ and zero. The half-$L^1$ sum proves the equality. The two extremal initial laws have disjoint supports, giving the initial distance.
\end{proof}

The gain $g_E(t)$ quantifies the separation of the entire three-level readout distributions. For two equally likely preparations with total-variation distance $d$, the optimal binary success probability is $(1+d)/2$. Thus Eq.~\eqref{eq:edgeTV} translates sensor position into a precise discrimination comparison. For a known nonzero gain, readouts from repeated preparations at the same elapsed time have population mean $m_\tau(t)$ and determine
\begin{equation}
 \tau=\frac12\left(1-\frac{m_\tau(t)}{g_E(t)}\right),
 \qquad S_\tau=\frac{m_\tau(t)}{3g_E(t)}.
 \label{eq:population-inversion}
\end{equation}
Online Resource~1, Sections~S2--S3, treats uncertainty in the measured mean and calibrated gain.

\section{Sensor comparison under a local hopping defect}
\label{sec:spatial}

The exact central blindness in Proposition~\ref{prop:even} relies on
reflection symmetry. We now change the hopping rate on the bond next to
the edge sensor and compare the two observations under this one modified
generator. The edge response is produced locally, whereas an effect of
the broken reflection must propagate to the center. Keeping these two
processes separate gives a spatial bound on the whole central record.

Use the even-ring preparation of Proposition~\ref{prop:even}, with
\[
 L=2m\ge8,\qquad i_-=m-1,\quad i_0=m,\quad i_+=m+1,\quad j=m-2.
\]
For the rest of this section, omit the superscript \(L\) on its
preparations. On \(h=\{j,i_-\}\), replace the vacancy-hopping rate \(D\) by
\(D+\delta\), with the same change for both charge signs. All other
events retain the spatially uniform rates in Table~\ref{tab:events}.
Write \(B_h^\delta\) for this generator. The rates
\(D,G_a,G_c,g,D+\delta\) are finite and nonnegative; \(\delta\) may have
either sign. Every preparation is compared under the same
\(B_h^\delta\).

Let \(\mathcal P_{\tau,C}^{\delta,T}\) be the law of the entire path
\((q_0(X_s))_{0\le s\le T}\), including its jump times, and let
\(\mathcal P_{\tau,E}^{\delta,T}\) be the law of the single reading
\(q_j(X_T)\). Define the extremal-preparation distances and edge mean by
\begin{align}
 d_C(T)&=\|\mathcal P_{0,C}^{\delta,T}
                   -\mathcal P_{1,C}^{\delta,T}\|_{\rm TV},&
 d_E(T)&=\|\mathcal P_{0,E}^{\delta,T}
                   -\mathcal P_{1,E}^{\delta,T}\|_{\rm TV},\notag\\
 g_{E,\delta}(T)&=\nu_+\exp(TB_h^\delta)q_j.&
 \label{eq:defectdistances}
\end{align}
The subscripts \(0\) and \(1\) label the two extremal preparations. Put
\begin{equation}
 \lambda_0=\max\{D,G_a,2G_c\},\qquad
 \lambda=\lambda_0+|\delta|.
 \label{eq:defectlambda}
\end{equation}
The maximum in \(\lambda_0\) is sufficient because hopping,
annihilation and creation are enabled by mutually exclusive bond
configurations.

\begin{theorem}[Local response and central-path bound]
\label{thm:spatial}
For the modified model just defined,
\begin{equation}
 g_{E,\delta}(0)=g_{E,\delta}'(0)=0,\qquad
 g_{E,\delta}''(0)=\frac{(D+\delta)(2D-G_a)}{3}.
 \label{eq:defectcurvature}
\end{equation}
The extremal-preparation distances satisfy
\begin{equation}
 d_E(T)=|g_{E,\delta}(T)|,\qquad d_C(T)\le\beta_L(T),
 \label{eq:defectendpoint}
\end{equation}
where
\begin{equation}
 \beta_L(T)=
 \min\left\{1,\ 1-e^{-2|\delta|T},\
 2|\delta|\left[
 \frac{\lambda^{m-2}T^{m-1}}{(m-1)!}
 +\frac{\lambda^{m+1}T^{m+2}}{(m+2)!}
 \right]\right\}.
 \label{eq:spatialpathbound}
\end{equation}
For all \(\tau,\tau'\in[0,1]\),
\begin{align}
 \|\mathcal P_{\tau,C}^{\delta,T}
       -\mathcal P_{\tau',C}^{\delta,T}\|_{\rm TV}
 &=d_C(T)|\tau-\tau'|
 \le\beta_L(T)|\tau-\tau'|,\notag\\
 \|\mathcal P_{\tau,E}^{\delta,T}
       -\mathcal P_{\tau',E}^{\delta,T}\|_{\rm TV}
 &=|g_{E,\delta}(T)|\,|\tau-\tau'|.
 \label{eq:defectfamilyTV}
\end{align}
\end{theorem}

\begin{proof}
Charge conjugation still commutes with \(B_h^\delta\) and interchanges
\(\nu_+\) and \(\nu_-\). The three-value calculation of
Proposition~\ref{prop:edgeTV} therefore gives the edge identity. The
dependence of either observation law on \(\tau\) is affine, so each
difference of laws is \(\tau-\tau'\) times its extremal-preparation difference.

Reflection fixes the central observable and exchanges the two
preparations. It moves \(h\) to
\(h^R=\{m+1,m+2\}\). Consequently the central extremal-preparation distance equals
the distance obtained by starting both chains from \(\nu_+\), with
defects at \(h\) and \(h^R\), respectively. Couple their common updates
and put one additional (residual) clock of rate \(|\delta|\) on each exceptional
bond. A disagreement between the coupled chains can reach the center only after a residual event,
followed by a time-ordered sequence of bond updates. From either source
bond, the two simple routes to \(0\) have \(m-2\) and \(m+1\)
propagation bonds. The expected number of source-event/route tuples of
length \(d\) is at most
\[
 |\delta|\lambda^d\,\frac{T^{d+1}}{(d+1)!}.
\]
Summing over the two sources and two routes gives the polynomial term
in Eq.~\eqref{eq:spatialpathbound}. The other terms follow from TV being at
most one and from the probability that a residual clock rings. This
coupling keeps the entire central paths equal until the center is
reached, so the bound is on path laws. Appendix~\ref{app:spatialdefect}
supplies the common-clock construction, the causal-path argument and
the full-generator calculation of Eq.~\eqref{eq:defectcurvature}.
\end{proof}

The coupling and ordered propagation arguments use established tools
for Markov reaction systems and local trajectory
comparison~\cite{anderson2012,ganguly2024}. Here the two source locations,
route lengths and edge second derivative are explicit consequences of the
specified charge preparation and defect. For \(L=10\), the propagation
lengths are \(3\) and \(6\); the additional source event produces the
powers \(T^4\) and \(T^7\) in the central bound. The reservoir can alter
an existing local difference, but its one-site events cannot shorten
either route.

\begin{proposition}[Short-time ordering for a fixed admissible defect]
\label{prop:spatialshorttime}
Suppose in addition that
\begin{equation}
 D+\delta>0,\qquad G_a\ne2D.
 \label{eq:defectnondegenerate}
\end{equation}
For every fixed ring and fixed finite rates satisfying these conditions,
there is a \(T_*>0\) such that, for \(0<T<T_*\), the edge snapshot has
strictly larger TV separation than the entire central path for every
pair of distinct preparations:
\begin{equation}
 \|\mathcal P_{\tau,E}^{\delta,T}
       -\mathcal P_{\tau',E}^{\delta,T}\|_{\rm TV}
 >
 \|\mathcal P_{\tau,C}^{\delta,T}
       -\mathcal P_{\tau',C}^{\delta,T}\|_{\rm TV},
 \qquad \tau\ne\tau'.
 \label{eq:fixeddefectordering}
\end{equation}
\end{proposition}
\begin{proof}
The finite-state semigroup is analytic. Equation~\eqref{eq:defectcurvature}
gives
\[
 |g_{E,\delta}(T)|
 =\frac{|(D+\delta)(2D-G_a)|}{6}\,T^2+O(T^3).
\]
The polynomial central bound is \(O(|\delta|T^{m-1})\), with \(m-1\ge3\).
Its ratio to the nonzero leading edge response tends to zero. If
\(\delta=0\), the central distance is identically zero by reflection.
Equation~\eqref{eq:defectfamilyTV} gives the conclusion for all distinct
parameter pairs.
\end{proof}

The time interval in Proposition~\ref{prop:spatialshorttime} depends on the fixed rates and defect strength. Its second-order test applies when $(D+\delta)(2D-G_a)\ne0$; higher-order responses at the degenerate rates require a separate calculation. The exact all-time closure at $G_a=2D$ in Proposition~\ref{prop:curvature} is a property of spatially uniform dynamics.

The comparison has an operational meaning for binary discrimination of any two preparations in this family. At $\delta=0$, reflection makes the central path exactly uninformative. With a defect, the upper bound quantifies how quickly that path can become sensitive, while the nearby edge already has a response of order $T^2$.

\section{A finite-time comparison on ten sites}
\label{sec:finitetime}
We now evaluate the comparison at the fixed time $t_0=T=7/10$ on the ten-site ring with nominal rates~\eqref{eq:nominal}; $T$ is also the duration of the central observation window. Figure~\ref{fig:response} shows the response over time.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{response_figure.pdf}
\caption{Nominal local charge response on the ten-site ring for the two cyclic preparations. (a) The numerical $m_+(t)$ and the cubic lower bound in Eq.~\eqref{eq:nominalwindow}. The dotted line is $t_*=125/12318$, which maximizes that lower bound; the two dots show the numerical response and bound at this time. The bound reaches zero at $125/8212$. (b) The blue dot marks the numerical local maximum near $t=0.70076$ in the displayed interval. The positive curve is a double-precision master-equation solution; $m_-(t)=-m_+(t)$ follows by charge conjugation. Time is in nominal units. Section~\ref{sec:certified-finite-time} separately certifies $m_+(0.7)$ including arithmetic error.}
\label{fig:response}
\end{figure}
\FloatBarrier

\subsection{A finite-time edge response}
\label{sec:certified-finite-time}
The nominal response in Fig.~\ref{fig:response} remains positive well beyond the interval supplied by the local cubic bound. For the ten-site calculation we choose the rational time $t_0=7/10$, close to the numerical local maximum near $t=0.70076$ in that figure. Exact integer iterates give the following gain interval.

\begin{proposition}[Nominal finite-time response]
\label{prop:fixed-time-certificate}
For $L=10$ and $\theta=\theta_0$, the extremal-preparation gain satisfies
\begin{equation}
0.006494754019\le g_E(t_0)\le0.006494754020.
\label{eq:fixed-time-gain}
\end{equation}
\end{proposition}
\begin{proof}
The event table gives maximum escape rate $22$. The integer matrix
$\mathsf U=220I+10B_{\theta_0}$ is nonnegative with row sums $220$.
An integer fixed-point evaluation of the positive uniformization series,
together with rational exponential and tail bounds, encloses the gain.
Appendix~\ref{app:fixed-time-certificate} gives the construction and its
arithmetic error bound. Equation~\eqref{eq:fixed-time-gain} rounds the exact rational interval outward.
\end{proof}

By Proposition~\ref{prop:edgeTV}, this interval also encloses the total-variation distance between the two extremal edge-readout laws. Under equal prior probabilities, the corresponding optimal single-snapshot success probability is about $50.325\%$, compared with $50\%$ for the uniform chain's central path. The finite-time result establishes a strict position dependence with a small single-snapshot effect.

\subsection{Finite-time bounds with rate uncertainty}
\label{sec:weakasymmetry}
All preparations and repetitions use one fixed actual generator.
For the ten-site example, let the common rates satisfy
\begin{equation}
 D=1+\delta_D,\quad G_a=1+\delta_A,\quad
 G_c=\tfrac12(1+\delta_C),\quad g=\tfrac35(1+\delta_g),
 \qquad |\delta_j|\le r<1/3.
 \label{eq:ratebox}
\end{equation}
Raising and lowering reservoir rates are equal. On bond $(3,4)$ change
the vacancy-hopping rate to $D+\delta$, with the same change for both charge
signs and $|\delta|\le\epsilon$. Assume $r,\epsilon\ge0$ and $r+\epsilon\le1$.
The uniform reference already has a readable edge; a nonzero defect
removes the reflection protection of the central path.

With $T=7/10$ and the certified lower gain $\ell=0.006494754019$, put
\begin{align}
 \ell_{r,\epsilon}&=\ell-44Tr-2T\epsilon,
 \label{eq:lateperturbedgain}\\
 \bar\lambda&=1+r+\epsilon,\notag\\
 \bar\beta_{10}&=\min\left\{1,\,2\epsilon T,\,
 2\epsilon\left[
 \frac{\bar\lambda^3T^4}{24}+
 \frac{\bar\lambda^6T^7}{5040}\right]\right\}.
 \label{eq:latecentralspatial}
\end{align}
The constant $44$ is specific to the ten-site generator. The two terms
in the polynomial correspond to three and six propagation bonds after
a defect event, respectively.

\begin{proposition}[A rigorous finite-time sensor comparison]
\label{prop:lateasymmetry}
For every pair of preparations under the same allowed generator,
\begin{align}
 \|\mathcal P_{\tau,C}-\mathcal P_{\tau',C}\|_{\rm TV}
 &\le\bar\beta_{10}|\tau-\tau'|,\notag\\
 \|\mathcal P_{\tau,E}-\mathcal P_{\tau',E}\|_{\rm TV}
 &\ge\max\{0,\ell_{r,\epsilon}\}|\tau-\tau'|.
 \label{eq:lateTVgap}
\end{align}
Thus $\ell_{r,\epsilon}>\bar\beta_{10}$ certifies a strict edge-snapshot
advantage for every distinct $\tau,\tau'$.
\end{proposition}
\begin{proof}
The common-rate perturbation has generator norm at most $44r$.
Markov contraction and Duhamel's identity bound the loss of edge mean by
$44Tr$. A common-clock coupling for the changed bond adds at most
$2\epsilon T$ to this mean error. These estimates give
$\ell_{r,\epsilon}$; Appendix~\ref{app:weakasymmetry} gives their derivation.
For the central path use Theorem~\ref{thm:spatial}. In the rate box,
$\max(D,G_a,2G_c)+|\delta|\le1+r+\epsilon$, so its path bound is at most
$\bar\beta_{10}$. Charge conjugation gives the edge TV identity and
affine mixing gives the factor $|\tau-\tau'|$.
\end{proof}

The common-rate estimate sums the perturbations over the whole ring and grows linearly with ring length. At $T=0.7$ its contribution is $44Tr=30.8r$; even at $\epsilon=0$, this lower bound is positive only for $r<2.1087\times10^{-4}$. The value $r=10^{-5}$ used below leaves room for both common-rate error and a local defect. The small certified radius reflects the conservative global norm estimate. Outside this radius, the actual edge response requires a sharper sensitivity calculation.

Table~\ref{tab:spatialbudgets} displays two examples at $r=10^{-5}$.
The case $\epsilon=0.004$ is certified by the spatial estimate even though
the distance-free central bound $2\epsilon T=0.0056$ exceeds the edge
lower bound. Figure~\ref{fig:finitebounds} compares both central upper bounds against the edge lower bound.
At this fixed $r$, the sufficient spatial inequality holds up to a
boundary of approximately $\epsilon=0.004355933$; its exact rational
enclosure is supplied with the calculation. This threshold describes the sufficient inequality $\ell_{r,\epsilon}>\bar\beta_{10}$.

\begin{table}[htbp]
\centering
\caption{Rigorous TV bounds for the extremal preparations at $L=10$, $T=0.7$, $r=10^{-5}$.
Upper bounds are rounded upward and lower bounds downward.
For general preparations, multiply all three bounds by $|\tau-\tau'|$.}
\label{tab:spatialbudgets}
\begin{tabular}{rrrr}
\toprule
$\epsilon$ & Edge lower & Central upper & Gap lower\\
\midrule
0.001 & 0.004786754019 & 0.000020101899 & 0.004766652120\\
0.004 & 0.000586754019 & 0.000081133899 & 0.000505620120\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[!ht]
\centering
\includegraphics[width=0.94\linewidth]{spatial_finite_time_bounds.pdf}
\caption{Rigorous bounds for the extremal preparations for $L=10$, $T=0.7$ and
$r=10^{-5}$. The edge lower bound is unchanged by the spatial refinement.
The distance-free central upper bound counts any defect event, while the
spatial bound also requires propagation to site $0$. The shaded region
marks strict separation using the spatial bound. Hopping mismatch is
shown relative to nominal $D_0=1$; panel (b) resolves the small central
spatial bound on a finer scale. The curves evaluate Eqs.~\eqref{eq:lateperturbedgain} and~\eqref{eq:latecentralspatial}.}
\label{fig:finitebounds}
\end{figure}

\FloatBarrier

\section{Discussion}
\label{sec:prior}
\subsection{Non-gradient current as a local readout mechanism}
The omitted quantity is the signed imbalance of the two orientations of an adjacent unlike-charge pair. In Eq.~\eqref{eq:current} it multiplies $G_a-2D$, while the ordinary charge gradient depends only on one-site means. This identity holds for every configuration of the model, at any occupancy. Averaging it shows directly where the mean equation depends on charge--occupation correlations. The six-state preparation isolates that dependence by holding the ordinary charge moments and complete occupancy-pattern law fixed.

In this preparation the oriented correlation produces a first-order change at the hidden boundary. One further hop carries that change to the initially empty visible edge, producing the second derivative in Eq.~\eqref{eq:curvature}. At the uniform gradient balance the correlation term cancels, and the mean-charge equations close. Thus the preparation gives an exact test of the physical distinction between a closed charge-mean description and the full reaction--diffusion dynamics. The statistic is charge-odd, whereas occupancy is charge-even; charge conjugation consequently gives opposite edge means but identical occupancy histories for the two extremal preparations.

The current mechanism and the preparation classification have different scopes. The current identity applies across the configuration space. The one-parameter classification and explicit sensor comparison use the stated three-site preparation, geometry and rates. Larger hidden regions can support additional unconstrained correlations and require their own classification. The present family is a minimal exact benchmark for separating the orientation response from differences in the prescribed initial records.

\subsection{Symmetry, distance and the observation comparison}
The uniform chain's central blindness is a consequence of reflection and holds at every observation duration. A local hopping defect breaks that symmetry. The resulting central sensitivity is bounded by a defect event followed by a sequence of bond updates; the shortest route determines the power $T^{m-1}$ in the upper bound. When $(D+\delta)(2D-G_a)\ne0$, the neighboring edge already responds at order $T^2$. This difference of orders yields the short-time pairwise discrimination advantage, while the finite-time example shows how the distance-sensitive bound can establish an ordering that the bound based on any defect event cannot establish.

A simple baseline helps locate this result relative to general observation theory. The four-state unit-rate cycle used by Confortola and Fuhrman~\cite[Sec.~1]{confortola2013}, $1\to2\to3\to4\to1$, with $h_C(1)=h_C(3)=1$ and $h_C(2)=h_C(4)=0$, has the same entire $h_C$ history from initial states $1$ and $3$ under a shared Poisson count. Adding $h_E(x)=\mathbf1_{\{x=2\}}$ gives the direct calculation
\begin{equation}
 \Prob_1(h_E(X_T)=1)-\Prob_3(h_E(X_T)=1)=e^{-T}\sin T.
 \label{eq:fourstate}
\end{equation}
Its second snapshot therefore has TV distance $e^{-T}|\sin T|$, while the first path has distance zero. The cycle and first output are the cited example; the additional output and calculation are supplied here. The charge-field result adds a complete family with matched physical records, the microscopic current producing its response, and an explicit comparison after spatial symmetry is broken.

Reza and Faraji's preprint (2026, \href{https://arxiv.org/abs/2608.07728}{arXiv:2608.07728v1}) considers a Gaussian space--time comparison: with the same target prior, equal information operators give equal optimal Bayes risks for every integrable loss. The present discrete model gives a pairwise binary-discrimination comparison through its local current and propagation bound.

\subsection{Calibration and quantitative reach}
Equation~\eqref{eq:population-inversion} converts a population edge mean into a preparation parameter when the gain for the actual generator is known. Online Resource~1, Sections~S2--S3, develops the corresponding sampling and ratio intervals using Hoeffding's inequality~\cite{hoeffding1963} and the confidence-set construction of von Luxburg and Franz~\cite{vonluxburg2009}. Section~S1.5 gives finite-time sufficient sample sizes for independent pairs from two labeled preparation sources. These statistical consequences quantify the cost of measuring the small mean response under specified calibration assumptions.

A sharper local sensitivity estimate would test a wider range of common-rate errors using the same preparation and current mechanism. The present results establish correlation readout and sensor-position ordering at the stated rates and scales.

\section{Conclusion}
The exact classification identifies one missing orientation parameter in the constrained preparation. The current identity shows how this two-site charge--occupation correlation enters the local mean dynamics away from the uniform gradient balance. The benchmark specifies both a missing initial descriptor and a local observable that reads it.

Reflection and local propagation determine where this information becomes visible. For each fixed admissible hopping defect with a nonzero second-order edge response, a nearby snapshot has greater pairwise TV separation than the central history over the same sufficiently short interval. The ten-site calculation at $t=0.7$ supplies a finite-time instance with explicit uncertainty bounds.

\appendix
\section{Six-state classification}
\label{app:classification}
For the state order in the proof of Theorem~\ref{thm:family}, the positive and negative marginal equations can be written
\begin{align*}
 z_1+z_6&=1/3,&z_3+z_5&=1/3,\\
 z_2+z_5&=1/3,&z_1+z_4&=1/3,\\
 z_3+z_4&=1/3,&z_2+z_6&=1/3.
\end{align*}
They give $z_1=z_2=z_3=1/3-z_6$ and $z_4=z_5=z_6$. Summing the three positive-charge marginal equations already gives normalization. Adding the $S$ equation increases the constraint rank from five to six. These equations determine the complete joint preparation law on the six-state support.

\section{Local remainder bounds and observation windows}
\label{app:local}
Each application of $B$ enlarges the support of $q_3$ by at most one site on either side. The functions $Bq_3$, $B^2q_3$ and $B^3q_3$ therefore use three, five and seven sites. Enumeration of the corresponding $27$, $243$ and $2187$ ternary patterns gives the exact nominal norm
\begin{equation}
 \norm{B_{\theta_0}^{\,3}q_3}=8212/125.
 \label{eq:exactnorm}
\end{equation}
All neighboring bond events meeting the current support and all reservoir events on it are included. Every seven-site pattern extends to a state on each even ring $L\ge8$, which establishes the size-independent bound in Proposition~\ref{prop:even}.

For a fixed spatially uniform generator, Taylor's integral formula is
\[
 g_E(t)=\nu_+q_3+t\nu_+B_\theta q_3
 +\tfrac12t^2\nu_+B_\theta^2q_3
 +\tfrac12\int_0^t(t-u)^2\nu_+P_u^\theta B_\theta^3q_3\dd u.
\]
At nominal rates, Markov contraction and Eq.~\eqref{eq:curvature} give
\begin{equation}
 g_E(t)\ge\frac{t^2-(8212/125)t^3}{6}>0,
 \qquad0<t<125/8212.
 \label{eq:nominalwindow}
\end{equation}
The cubic lower bound is largest at
\begin{equation}
 t_*=125/12318,\qquad \ell_0=15625/2731196232.
 \label{eq:nominalbest}
\end{equation}

For the common relative-rate box in Eq.~\eqref{eq:ratebox}, with no bond defect, let $c_\gamma(x)$ be the exact coefficient of the perturbation monomial with multi-index $\gamma$ in $B_\theta^3q_3(x)$. Set
\begin{align}
 K(r)&=(1-r)(1-3r),\label{eq:K}\\
 C_3(r)&=\max_x\left[|c_0(x)|+\sum_{\gamma\ne0}|c_\gamma(x)|r^{|\gamma|}\right].
 \label{eq:C3}
\end{align}
The finite polynomial calculation uses $10B_\theta$, whose coefficients are integers, and divides its successive powers by $10$, $100$ and $1000$. At $r=0$, $C_3(r)$ is the exact norm above; for $r>0$ it is a coefficientwise triangle bound. Since $D(2D-G_a)\ge K(r)$,
\begin{align}
 g_E(t)&\ge[K(r)t^2-C_3(r)t^3]/6>0
 \quad(0<t<K(r)/C_3(r)),\notag\\
 t_*(r)&=\frac{2K(r)}{3C_3(r)},\qquad
 \ell_r=\frac{2K(r)^3}{81C_3(r)^2}.
 \label{eq:uniformwindow}
\end{align}
The response at $t_*(r)$ is at least $\ell_r$ for every generator in this box. At $r=1/3$ the box contains the uniform gradient point $D=2/3$, $G_a=4/3$, $G_c=1/2$, $g=3/5$, where the mean response vanishes for all times. This sets a structural limit on a uniformly positive mean-response bound for the specified family.

For Fig.~\ref{fig:response}, a separate double-precision sparse matrix-exponential calculation evolves the three cyclic initial states on the $3^{10}$-state space. Normalization and independent positive-uniformization checks agree to $10^{-12}$ at the reported test times; each omitted Poisson tail is below $10^{-15}$. These numerical checks control truncation and consistency. Appendix~\ref{app:fixed-time-certificate} supplies the arithmetic enclosure at $t=0.7$. Online Resource~1 includes the exact local tables, numerical response data, plotting code and the sampling consequences of these lower bounds.

\section{Coupling and local response with a hopping defect}
\label{app:spatialdefect}

This appendix proves the path bound and second derivative used in
Theorem~\ref{thm:spatial}. All rates, sources and observations are
those of Section~\ref{sec:spatial}.

\subsection{Reflection and common clocks}
\label{app:spatialclocks}

Let \(R\) be reflection \(i\mapsto-i\pmod{2m}\), acting on states and
paths. It fixes the central charge, sends \(\nu_+\) to \(\nu_-\), and
conjugates the generator as
\[
 RB_h^\delta R=B_{h^R}^\delta,\qquad
 h^R=\{m+1,m+2\}.
\]
The two central laws can therefore be compared using the same random
initial full configuration \(X_0\sim\nu_+\), once with generator
\(B_h^\delta\) and once with \(B_{h^R}^\delta\). This representation converts the same-generator preparation comparison into a same-initial-state comparison of reflected generators. For \(L\ge8\), the
two exceptional bonds are distinct and disjoint.

If \(\lambda_0=\max\{D,G_a,2G_c\}>0\), use an independent marked
Poisson proposal clock of rate \(\lambda_0\) on each bond. At either exceptional
bond the common hopping rate is
\[
 D_{\rm common}=\min\{D,D+\delta\};
\]
on every other bond it is \(D\).
When a pair contains one charge and one vacancy, a common proposal
performs the swap with probability \(D_{\rm common}/\lambda_0\).
For opposite charges it annihilates the pair with probability
\(G_a/\lambda_0\). For two vacancies it chooses each of the two
creation orientations with probability \(G_c/\lambda_0\), using
disjoint mark intervals. In the remaining cases it does nothing.
The same proposal and mark update both chains. The configuration
classes enabling these transitions are mutually exclusive, so these
probabilities implement the common bond generator. If \(\lambda_0=0\),
the common bond generator is zero and these clocks are omitted; the
residual clocks below still implement any positive hopping defect.

At each of \(h\) and \(h^R\), add an independent residual clock of rate
\(|\delta|\). It performs the vacancy swap only in the chain with the
larger hopping rate at that bond, and does nothing unless the current
pair contains exactly one vacancy. There are two residual clocks,
including when \(\delta<0\); their total rate is \(2|\delta|\).
Together with the common proposals they give both marginal bond
generators exactly. At each site, use shared raising and lowering
reservoir clocks of rate \(g\) each.

All clocks on different bonds or sites, and their marks, are
independent. The union of proposals and residual events on any bond
has rate at most \(\lambda=\lambda_0+|\delta|\). Independent dummy
events, with identity updates, may be added to reach this rate on
every bond. These event processes will be used only as an upper
bound on propagation. The construction is the common-rate and
residual-clock coupling used for stochastic reaction
systems~\cite{anderson2012}.

\subsection{A discrepancy must follow an ordered spatial route}
\label{app:spatialancestry}

To bound the spread of a discrepancy, start an affected-site set $\mathcal D_t$ from the empty set. Each residual event adds both endpoints of its bond, and each bond event touching the set adds the other endpoint. Once included, a site remains in $\mathcal D_t$. Shared one-site reservoir events leave this set unchanged.

At every time, the set of sites where the two actual configurations
differ is contained in this affected-site set. To see this, order the
finitely many clock events in a bounded time interval and argue by
induction. A shared update gives identical local outputs whenever
its local inputs agree. If they differ, the affected-site rule covers
all touched sites. A residual update can create disagreement only
at the source endpoints already included in $\mathcal D_t$. A one-site update
cannot transfer a disagreement to another site.

If the central observed paths differ at any time before \(T\), site
\(0\) must therefore have entered $\mathcal D_t$. Trace its first-arrival
ancestry backward. Each newly reached vertex has a parent with
an earlier arrival time, and the ancestry ends at a residual
event. Thus it gives a sequence of strictly increasing event
times along a simple spatial path. A path can start at the last
source-bond endpoint visited, since both endpoints entered $\mathcal D_t$
at the original residual event. The remaining propagation route
then avoids that source bond.

Removing a source bond from the ring gives a path graph. The two
routes from its endpoints to site \(0\) have lengths
\[
 d_1=m-2,\qquad d_2=m+1,
\]
for either \(h\) or \(h^R\). One residual event is needed in addition
to these propagation events. This ancestry construction counts all
possible source events, including repeated events during the
window. If the other exceptional bond lies on a propagation
route, its residual events are included in that bond's proposal
envelope. They do not invalidate the ancestry or omit any possible
discrepancy.

This argument is a specialization of graphical local-trajectory
comparison~\cite{ganguly2024}. In particular, on the event that the
center stays outside $\mathcal D_t$, the two central records agree throughout
\([0,T]\), including all jump times. 

\subsection{Counting source and propagation events}
\label{app:spatialcount}

Fix one source and one of its two routes, of length \(d\). The source
clock has rate \(|\delta|\). It is independent of the \(d\) bond
envelopes on the route because the route omits the source bond and
uses distinct bonds. Each envelope has rate at most \(\lambda\).
The expected number of tuples with source time \(s\) and propagation
times \(t_1,\ldots,t_d\), ordered along the route, is at most
\begin{align}
 &|\delta|\lambda^d
 \int_{0<s<t_1<\cdots<t_d<T}
       \mathrm ds\,\mathrm dt_1\cdots\mathrm dt_d\notag\\
 &\hspace{35mm}
 =|\delta|\lambda^d\frac{T^{d+1}}{(d+1)!}.
 \label{eq:ordereddefecttuple}
\end{align}
The probability that at least one such tuple exists is no larger
than its expected count. A union bound over both routes and both
source clocks gives the polynomial term in
Eq.~\eqref{eq:spatialpathbound}. Alternatively, a central discrepancy
requires at least one residual event, whose probability is
\(1-\exp(-2|\delta|T)\). Coupling bounds the TV distance of the
complete observed path laws by either probability; TV is also at
most one. This proves the central bound.

For either observation \(O=C,E\), linearity in the initial law gives
\[
 \mathcal P_{\tau,O}^{\delta,T}
 -\mathcal P_{\tau',O}^{\delta,T}
 =(\tau-\tau')\bigl(
   \mathcal P_{1,O}^{\delta,T}-\mathcal P_{0,O}^{\delta,T}\bigr).
\]
Homogeneity of total variation gives the exact parameter scaling in Eq.~\eqref{eq:defectfamilyTV}.

\subsection{The edge second derivative from the full generator}
\label{app:defectcurvature}

Put \(D'=D+\delta\), and abbreviate \(B_h^\delta\) by \(B\). The
full-state identity for the edge charge is
\begin{align}
 Bq_j={}&D(q_{j-1}-q_j)+D'(q_{i_-}-q_j)-gq_j\notag\\
       &+(G_a-2D)\sigma(q_{j-1},q_j)
        -(G_a-2D')\sigma(q_j,q_{i_-}).
 \label{eq:defectfullcurrent}
\end{align}
It holds on the whole configuration space, with
\(\sigma\) defined in Eq.~\eqref{eq:sigma}. The initially empty
sites and the zero mean of \(q_{i_-}\) give
\(\nu_+q_j=\nu_+Bq_j=0\).
Apply \(B\) to Eq.~\eqref{eq:defectfullcurrent} before averaging:
\begin{align}
 \nu_+B^2q_j={}&
 D\nu_+Bq_{j-1}+D'\nu_+Bq_{i_-}
 -(D+D'+g)\nu_+Bq_j\notag\\
 &+(G_a-2D)\nu_+B\sigma(q_{j-1},q_j)
 -(G_a-2D')\nu_+B\sigma(q_j,q_{i_-}).
 \label{eq:defectsecondgenerator}
\end{align}
The terms can be evaluated from the six prepared configurations:
\begin{align}
 \nu_+Bq_{j-1}&=0,&
 \nu_+Bq_j&=0,&
 \nu_+Bq_{i_-}&=\frac{2D-G_a}{3},\notag\\
 \nu_+B\sigma(q_{j-1},q_j)&=0,&
 \nu_+B\sigma(q_j,q_{i_-})&=0.&
 \label{eq:defectlocalaverages}
\end{align}

For completeness, the incoming defective-bond current into \(i_-\)
has zero initial expectation. The unmodified hidden bond
\((i_-,i_0)\), with \(\nu_+\sigma(q_{i_-},q_{i_0})=1/3\), produces the displayed
value of \(\nu_+Bq_{i_-}\); all linear charge terms have zero mean.
For \(\sigma(q_{j-1},q_j)\), a hop leaves at least one argument zero,
single-site events do the same, and the two pair-creation
orientations cancel.

For \(\sigma(q_j,q_{i_-})\), a defective-bond hop again leaves one
argument zero, and creation on that bond cancels between its two
orientations. Updates of \(i_-\) alone leave \(q_j=0\). The two reservoir
directions at \(j\) contribute \(-gq_{i_-}\) in total, while pair creation
on \((j-1,j)\) contributes \(-G_cq_{i_-}\). Their averaged contributions
vanish because \(\nu_+q_{i_-}=0\). These are all one-event contributions
that can make this statistic nonzero.

Only the \(D'\nu_+Bq_{i_-}\) term survives in
Eq.~\eqref{eq:defectsecondgenerator}, yielding
\[
 \nu_+B^2q_j=\frac{(D+\delta)(2D-G_a)}{3}.
\]
Finally, charge conjugation commutes with \(B\), interchanges the
extremal preparations and negates \(q_j\). It preserves
\(q_j^2\), so both extremal-preparation readouts have the same occupancy
probability and opposite means. Their three-value TV distance
is exactly \(|g_{E,\delta}(T)|\), as in
Proposition~\ref{prop:edgeTV}. This proves all parts of
Theorem~\ref{thm:spatial}.

\section{Integer finite-time response certificate}
\label{app:fixed-time-certificate}
Every state has total escape rate at most 22.  All nominal rates are integer
multiples of \(1/10\), so
\[
 \mathsf U=220I+10B_{\theta_0},\qquad P=\mathsf U/220
\]
is a nonnegative integer matrix divided by 220, with every row sum of
\(\mathsf U\) equal to 220.  Writing \(f=q_3\) and \(\omega=22t_0=77/5\),
\[
 \exp(t_0B_{\theta_0})f
 =e^{-\omega}\sum_{k=0}^{\infty}\frac{\omega^k}{k!}P^kf.
\]
For \(S=2^{48}\), set \(v_0=Sf\) and
\(v_{k+1}=\lfloor \mathsf Uv_k/220\rfloor\), componentwise.  Positivity and
preservation of constants imply
\[
 \frac{v_k}{S}\le P^kf\le\frac{v_k}{S}+\frac{k}{S}\mathbf1.
\]
All iterates satisfy \(|v_k|\le S\).  Every integer multiplication and
partial row sum has magnitude at most
\(220S=61\,924\,494\,876\,344\,320<2^{63}-1\), so signed 64-bit
integer arithmetic is exact here.

Put \(c_k=\omega^k/k!\), \(K=100\), and
\[
 E_K=\sum_{k=0}^Kc_k,\qquad
 R_K=\frac{c_{K+1}}{1-\omega/(K+2)}.
\]
The positive-series ratio bound gives
\[
 \frac{1}{E_K+R_K}\le e^{-\omega}\le\frac1{E_K},
 \qquad
 e^{-\omega}\sum_{k>K}c_k\le\frac{R_K}{E_K}.
\]
The last inequality also bounds the omitted response in absolute value,
because \(\|P^kf\|_\infty\le1\).  Averaging the integer bounds over the
three support states of \(\nu_+\), summing to \(K\), and evaluating all
interval operations as exact rational numbers yields
\[
 0.006494754019392166186621691995
 \le g_E(t_0)\le
 0.006494754019446877977275219710.
\]
These displayed endpoints are rounded outward; the full rational
endpoints and all integer iteration records are supplied with the code.
This proves the response enclosure in Proposition~\ref{prop:fixed-time-certificate}.

\section{Finite-time perturbation of the edge gain}
\label{app:weakasymmetry}
Let $B_\theta$ be the spatially uniform generator in Eq.~\eqref{eq:ratebox}
and $B_0$ the nominal ten-site generator. The absolute changes of
off-diagonal rates in each row sum to at most $r$ times the nominal escape
rate, hence at most $22r$. The diagonal doubles the row-sum bound:
$\|B_\theta-B_0\|_\infty\le44r$. Duhamel's identity and Markov contraction give
\[
 |\nu_+e^{TB_\theta}q_3-\nu_+e^{TB_0}q_3|\le44Tr.
\]
Couple the uniform chain and the single-defect chain from the same initial
state, sharing the minimum hopping rate on the exceptional bond and
adding one residual clock of rate $|\delta|$ to the chain with the larger
rate. Until this clock rings, their full states agree.
The path-coupling failure probability is at most
$1-e^{-|\delta|T}\le\epsilon T$. Since $q_3\in[-1,1]$, its mean changes
by at most $2\epsilon T$. Thus the defective edge mean is at least
$\ell-44Tr-2\epsilon T$.

For the central sensor, coupling each extremal preparation to its uniform reference
and applying the triangle inequality would give $2\epsilon T$.
Theorem~\ref{thm:spatial} instead uses the two mirror-image defect locations
and the distances to the sensor, yielding Eq.~\eqref{eq:latecentralspatial}.
Both constructions preserve charge conjugation and use the same actual
generator for the two preparations in the physical comparison.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} This research received no external funding.\par\smallskip
\noindent\textbf{Competing interests.} The author declares no competing interests.\par\smallskip
\noindent\textbf{Author contributions.} Rongzhen Dai is the sole author and is responsible for the study and manuscript.\par\smallskip
\noindent\textbf{Data and code availability.} Online Resource~1 supplies the exact-arithmetic scripts and reference outputs, integer uniformization certificate, spatial-bound calculations, numerical response data and plotting code supporting this theoretical study.\par\smallskip
\noindent\textbf{AI assistance.} Codex (OpenAI) assisted mathematical development, drafting, coding and literature analysis. The author takes responsibility for the work.\par\smallskip
\noindent\textbf{Supplementary information.} Online Resource~1: supplementary methods for sampling and calibration, with reproducible code, reference outputs and figure data.\par

\clearpage
\begingroup
\section*{Supplementary Material}
\ifcsname c@section\endcsname\setcounter{section}{0}\fi
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\ifcsname c@subsection\endcsname\setcounter{subsection}{0}\fi
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{subsection}}\fi
\ifcsname c@equation\endcsname\setcounter{equation}{0}\fi
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\ifcsname c@figure\endcsname\setcounter{figure}{0}\fi
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\ifcsname c@table\endcsname\setcounter{table}{0}\fi
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\ifcsname c@proposition\endcsname\setcounter{proposition}{0}\fi
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{supp.\arabic{proposition}}\fi
\ifcsname c@theorem\endcsname\setcounter{theorem}{0}\fi
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{supp.\arabic{theorem}}\fi
\ifcsname c@lemma\endcsname\setcounter{lemma}{0}\fi
\ifcsname theHlemma\endcsname\renewcommand{\theHlemma}{supp.\arabic{lemma}}\fi
\ifcsname c@corollary\endcsname\setcounter{corollary}{0}\fi
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{supp.\arabic{corollary}}\fi
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsubsection}{supp.\arabic{section}.\arabic{subsection}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\noindent This document gives observation windows, sufficient sample sizes, and preparation-recovery intervals for the charge model in the main article. The exact local and finite-time calculations, reference outputs, and verification scripts are supplied in Online Resource~1. All sampling statements specify independent preparations and a fixed common generator.

\section{Observation windows and sample sizes}
\label{sec:robust}
\subsection{Preparation and observation model}
The model has charges $q_i\in\{-1,0,1\}$ on an even periodic chain $L=2m\ge8$. Vacancy hopping has rate $D$, opposite-charge annihilation has rate $G_a$, and each orientation of pair creation has rate $G_c$. Each allowed one-site raising or lowering transition has rate $g$. The main article gives the generator $B_\theta$ and its nominal rates $\theta_0=(1,1,1/2,3/5)$.

The three hidden sites are $i_-=m-1$, $i_0=m$, and $i_+=m+1$; all other sites start at zero. If $e_{uv}$ has a positive charge at $u$ and a negative charge at $v$, the extremal preparations are
\[
\nu_+=\tfrac13(\delta_{e_{i_-i_0}}+\delta_{e_{i_0i_+}}+\delta_{e_{i_+i_-}}),
\qquad
\nu_-=\tfrac13(\delta_{e_{i_0i_-}}+\delta_{e_{i_+i_0}}+\delta_{e_{i_-i_+}}).
\]
Their convex family is $\nu_\tau=(1-\tau)\nu_++\tau\nu_-$, $0\le\tau\le1$. The edge sensor is $j=m-2$ ($j=3$ for $L=10$). Charge conjugation gives
\begin{equation}
\mu_\tau(t):=\E_{\nu_\tau}q_j(X_t)=(1-2\tau)g_E(t),\qquad
g_E(t):=\E_{\nu_+}q_j(X_t),\qquad S_\tau=(1-2\tau)/3.
\label{eq:gainidentity}
\end{equation}
Under uniform dynamics, $\mu_\tau$ is denoted $m_\tau^{(L)}$ in the main article ($m_\tau$ for $L=10$). Here $g_E$ is the edge response gain; $g$ is the reservoir rate. These definitions fix the ring size, time, and common actual generator. They also apply to the charge-symmetric hopping defect considered in the main article.

Two statistical tasks follow from this identity. A paired experiment tests whether two labeled sources have zero mean contrast. Preparation recovery estimates an unknown $\tau$ from repeated edge measurements and a calibrated gain. We give the paired test first and recovery intervals in Sections~\ref{app:inversion}--\ref{app:gain}.

\subsection{Local-time bounds and common rate uncertainty}
Use one fixed spatially uniform generator in the main article's relative-rate box, Eq.~(\mainref{eq:ratebox}), with $0\le r<1/3$, equal raising and lowering reservoir rates, and no additional hopping defect. Appendix~\mainref{app:local} defines $K(r)$, $C_3(r)$, $t_*(r)$ and $\ell_r$, and proves $g_{E,\theta}(t_*(r))\ge\ell_r$ on each even ring $L\ge8$ in Eq.~(\mainref{eq:uniformwindow}). We use the nominal values $t_*=t_*(0)$ and $\ell_0$ from its Eq.~(\mainref{eq:nominalbest}). Tables~\ref{tab:windows} and~\ref{tab:counts} below apply these bounds to sampling; Section~S1.5 gives the finite-time alternative.

\subsection{Source reversals and a paired test}
Allow reversals of the intended extremal preparations,
\begin{align}
\widetilde\nu_+&=(1-p_+)\nu_++p_+\nu_-,\notag\\
\widetilde\nu_-&=(1-p_-)\nu_-+p_-\nu_+,
\qquad0\le p_\pm\le\alpha<1/2.
\label{eq:sourceerror}
\end{align}
These errors preserve the initial matches and, for uniform dynamics, central-path equality. At $\alpha\ge1/2$, both source families contain $(\nu_++\nu_-)/2$, so identical source laws become possible.

Each independent pair contains one newly prepared trajectory from each fixed source law, evolved under the same generator and read at the same time. If $g_E(t)\ge\ell_*>0$, set
\begin{equation}
W_k=\tfrac12(q_{j,+}^{(k)}-q_{j,-}^{(k)})\in[-1,1],\qquad
s=(1-2\alpha)\ell_*.
\label{eq:paired}
\end{equation}
Then $\E W_k=(1-p_+-p_-)g_E(t)\ge s$. The local-time protocol takes $t=t_*(r)$ and $\ell_*=\ell_r$. A common closed affine mean-charge model, with the same initial mean vector for both sources, has zero mean contrast. The null tested here combines that zero contrast with independent bounded pairs.

\begin{theorem}[Sufficient sample size for the paired test]
\label{thm:test}
Assume independent newly prepared trajectory pairs and absolute recording error at most $\eta$ in each individual charge reading. Let $\widehat W_k$ be the recorded half-difference. Reject the zero-contrast null when $N^{-1}\sum_k\widehat W_k>s/2$. If
\begin{equation}
\Delta_{\mathrm{test}}=s/2-\eta>0,
\label{eq:margin}
\end{equation}
the false-positive probability under an independent bounded zero-contrast null and the miss probability under the stated alternative are each at most
\begin{equation}
\exp(-N\Delta_{\mathrm{test}}^2/2).
\label{eq:tails}
\end{equation}
In particular, $N=\lceil6/\Delta_{\mathrm{test}}^2\rceil$ independent pairs, or $2N$ total preparations, suffice for each error probability to be below five percent. Recording errors may be correlated or adversarial within their absolute bounds.
\end{theorem}
\begin{proof}
The recorded half-difference differs from the ideal one by at most $\eta$. A false positive requires an ideal empirical upper deviation of at least $\Delta_{\mathrm{test}}$ from zero. A miss under a mean of at least $s$ requires a lower deviation of at least $\Delta_{\mathrm{test}}$. The range length of each ideal $W_k$ is two, so Hoeffding's inequality~\cite{hoeffding1963} gives Eq.~\eqref{eq:tails}. The proposed count gives an exponent of at least three, and $e^{-3}<1/20$.
\end{proof}

Tables~\ref{tab:windows} and~\ref{tab:counts} give local-time windows and sufficient counts obtained from their lower bounds. The large counts reflect the small conservative cubic lower bounds entering a concentration inequality. The condition for raw charge readings is $\eta<(1-2\alpha)\ell_r/2$; ``not certified'' means that the displayed parameters give a nonpositive test margin.

\begin{table}[htbp]
\centering
\caption{Sufficient local-time windows and lower bounds; decimal entries are rounded to six significant digits. The upper endpoint is open. The displayed $t_*$ maximizes the cubic lower bound. At $r=0$, $C_3$ is the exact norm; at $r>0$, it is a coefficientwise triangle upper bound. Exact rational values are retained in the accompanying reference output.}
\label{tab:windows}
\begin{tabular}{lllll}
\toprule
$r$ & $C_3(r)$ & $K(r)/C_3(r)$ & $t_*(r)$ & $\ell_r$\\
\midrule
$0$ & $65.696$ & $0.0152216$ & $0.0101478$ & $5.72094\times10^{-6}$ \\
$1/100$ & $67.9949$ & $0.0141231$ & $0.00941541$ & $4.72948\times10^{-6}$ \\
$1/20$ & $77.712$ & $0.0103909$ & $0.00692729$ & $2.15276\times10^{-6}$ \\
$1/10$ & $91.4696$ & $0.00688753$ & $0.00459169$ & $7.37926\times10^{-7}$ \\
$1/5$ & $125.297$ & $0.00255392$ & $0.00170262$ & $5.1536\times10^{-8}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering\small
\caption{Sufficient independent pairs $N$ and total preparations $2N$ for the paired mean-response test, with each error below five percent. Ideal columns use $\alpha=\eta=0$; the mixed-error column uses $\alpha=1/10$ and per-charge $\eta=10^{-6}$. Counts use the cubic lower bound; \textnormal{not certified} denotes a nonpositive test margin.}
\label{tab:counts}
\begin{tabular}{llll}
\toprule
$r$ & Ideal pairs $N$ & Ideal total $2N$ & Mixed-error total $2N$\\
\midrule
$0$ & $733{,}292{,}087{,}643$ & $1{,}466{,}584{,}175{,}286$ & $7{,}229{,}311{,}838{,}508$ \\
$1/100$ & $1{,}072{,}963{,}196{,}695$ & $2{,}145{,}926{,}393{,}390$ & $15{,}088{,}806{,}450{,}668$ \\
$1/20$ & $5{,}178{,}675{,}693{,}890$ & $10{,}357{,}351{,}387{,}780$ & not certified \\
$1/10$ & $44{,}074{,}299{,}133{,}152$ & $88{,}148{,}598{,}266{,}304$ & not certified \\
$1/5$ & $9{,}036{,}281{,}796{,}824{,}020$ & $18{,}072{,}563{,}593{,}648{,}040$ & not certified \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\subsection{Calibrated three-level readout}
\begin{proposition}[Exact recovery of resolved charge levels]
\label{prop:rounding}
Suppose both the zero-contrast null and the physical alternative use the calibrated ideal alphabet $\{-1,0,+1\}$. For a recorded value $y$ with $|y-q|\le\eta<1/2$, define
\begin{equation}
R(y)=\begin{cases}
-1,&y<-1/2,\\
0,&-1/2\le y\le1/2,\\
+1,&y>1/2.
\end{cases}
\label{eq:rounding}
\end{equation}
Then $R(y)=q$ for every reading. The paired test based on
$W_k^R=[R(y_{k,+})-R(y_{k,-})]/2$ has each error below five percent for
\begin{equation}
N_R=\left\lceil24/s^2\right\rceil
\label{eq:roundedcount}
\end{equation}
independent pairs and threshold $s/2$.
\end{proposition}
\begin{proof}
The ideal levels are one unit apart, and an error smaller than half a level stays within the correct classification interval. Thus $W_k^R=W_k$ sample by sample. Theorem~\ref{thm:test} applies with zero effective recording error and $\Delta_{\mathrm{test}}=s/2$.
\end{proof}

For the local-time bound at $r=0$ and $\alpha=0.1$, this gives $2{,}291{,}537{,}773{,}884$ total preparations. The raw-mean rule with $\eta=10^{-6}$ gives $7{,}229{,}311{,}838{,}508$, approximately $3.15$ times as many. The level separation controls recording tolerance; the stated preparation and rate bounds still apply. Broader bounded continuous zero-contrast nulls are covered by the raw-mean test. The nonlinear classifier requires the three-level alphabet under both hypotheses because it can change the mean of a continuous null.

\subsection{Finite-time counts on ten sites}
For the ten-site ring at $t_0=7/10$, the integer calculation in the main article, Section~\mainref{sec:certified-finite-time}, gives
\begin{equation}
0.006494754019\le g_E(t_0)\le0.006494754020.
\label{supp:eq:fixed-time-gain}
\end{equation}
Using $\ell=0.006494754019$ with ideal sources and exact readout in Theorem~\ref{thm:test} gives
\begin{equation}
N=\left\lceil24/\ell^2\right\rceil=568\,966,
\qquad 2N=1\,137\,932.
\label{eq:fixed-time-count}
\end{equation}
For comparison, the nominal cubic lower bound at $t_*$ gives $1{,}466{,}584{,}175{,}286$ total preparations. Both counts are sufficient values for their respective fixed-time tests.

For common rates in the main article's Eq.~(\mainref{eq:ratebox}) and a hopping defect on bond $(3,4)$ with $|\delta|\le\epsilon$, assume $r,\epsilon\ge0$ and $r+\epsilon\le1$. The main article, Section~\mainref{sec:weakasymmetry}, gives
\begin{equation}
g_{E,\delta}(T)\ge\ell_{r,\epsilon}:=\ell-44Tr-2T\epsilon,
\qquad T=7/10.
\label{supp:eq:lateperturbedgain}
\end{equation}
The loss $44Tr$ comes from a global generator-norm bound on all ten sites. Its conservatism restricts the rate range covered by this finite-time guarantee. When $\ell_{r,\epsilon}>0$, source reversals give $s=(1-2\alpha)\ell_{r,\epsilon}$. The raw-mean test then uses
\begin{equation}
2N=2\left\lceil\frac{6}{(s/2-\eta)^2}\right\rceil,
\qquad \eta<s/2.
\label{eq:latepairedcount}
\end{equation}
For $r=10^{-5}$, $\epsilon=10^{-3}$, $\alpha=0.1$, and $\eta=10^{-4}$, the sufficient total is $3{,}643{,}938$. The spatial bound on the central observation changes the sensor comparison in the main article; these sample sizes are determined by the edge gain.

\begin{table}[htbp]
\centering\small
\caption{Ten-site finite-time bounds at $T=0.7$. The gain lower bound
$\ell_{r,\epsilon}$ is rounded down to nine decimal places in this table;
counts use its exact rational value. The total includes both sources in
every independent pair and guarantees each error below five percent.
The final row has no positive margin under this bound.}
\label{tab:latecounts}
\begin{tabular}{rrrrrr}
\toprule
$r$ & $\epsilon$ & $\alpha$ & $\eta$ & $\ell_{r,\epsilon}$ & Total $2N$\\
\midrule
$0$ & $0$ & $0$ & $0$ & $0.006494754$ & $1{,}137{,}932$ \\
$0$ & $0$ & $0.1$ & $0$ & $0.006494754$ & $1{,}778{,}018$ \\
$10^{-5}$ & $0$ & $0$ & $0$ & $0.006186754$ & $1{,}254{,}052$ \\
$10^{-4}$ & $0$ & $0$ & $0$ & $0.003414754$ & $4{,}116{,}446$ \\
$0$ & $10^{-3}$ & $0$ & $0$ & $0.005094754$ & $1{,}849{,}248$ \\
$10^{-5}$ & $10^{-3}$ & $0.1$ & $0$ & $0.004786754$ & $3{,}273{,}250$ \\
$10^{-5}$ & $10^{-3}$ & $0.1$ & $10^{-4}$ & $0.004786754$ & $3{,}643{,}938$ \\
$10^{-3}$ & $0$ & $0$ & $0$ & $-0.024305246$ & not certified \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\section{Preparation recovery with a calibrated gain}
\label{app:inversion}
Throughout this section, $\xi$ is a coverage failure probability. A known generator and a nonzero gain turn the edge mean in Eq.~\eqref{eq:gainidentity} into a preparation estimate.

\begin{proposition}[Preparation recovery at a visible edge]
\label{prop:inversion}
Fix a ring, a known generator, and a time $t$ with $g_E(t)\ne0$. The population mean $\mu=\mu_\tau(t)$ determines
\begin{equation}
\tau=\frac12\left(1-\frac{\mu}{g_E(t)}\right),\qquad
S_\tau=\frac{\mu}{3g_E(t)}.
\label{eq:inversion}
\end{equation}
For $n$ independent preparations, let $Y_k=q_j(X_t^{(k)})\in[-1,1]$ and assume $|\widehat Y_k-Y_k|\le\eta$ for each recorded reading. Put $\widehat\mu=n^{-1}\sum_k\widehat Y_k$ and
\begin{equation}
e_n=\eta+\sqrt{\frac{2\log(2/\xi)}{n}},\qquad0<\xi<1.
\label{eq:inversionerror}
\end{equation}
Suppose the gain estimate satisfies $|\widehat g_E-g_E(t)|\le\zeta<|\widehat g_E|$. With $\Pi_{[0,1]}$ denoting projection onto $[0,1]$, define
\begin{equation}
\widehat\tau=\Pi_{[0,1]}\frac{1-\widehat\mu/\widehat g_E}{2}.
\label{eq:tauestimator}
\end{equation}
Then, with probability at least $1-\xi$,
\begin{equation}
|\widehat\tau-\tau|\le\frac{e_n+\zeta}{2|\widehat g_E|}.
\label{eq:gainerror}
\end{equation}
If the gain bound itself has failure probability $\xi_g$, joint coverage is at least $1-\xi-\xi_g$.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:gainidentity} gives the population inversion. Hoeffding's inequality and the absolute recording-error bound give $|\widehat\mu-\mu|\le e_n$ with probability at least $1-\xi$. Since $|\mu/g_E(t)|=|1-2\tau|\le1$,
\[
\left|\frac{\widehat\mu}{\widehat g_E}-\frac{\mu}{g_E(t)}\right|
\le\frac{|\widehat\mu-\mu|}{|\widehat g_E|}
+\left|\frac{\mu}{g_E(t)}\right|
\frac{|g_E(t)-\widehat g_E|}{|\widehat g_E|}
\le\frac{e_n+\zeta}{|\widehat g_E|}.
\]
Projection cannot increase distance to $\tau\in[0,1]$. A union bound supplies the joint coverage when the gain bound is probabilistic.
\end{proof}

Thus $[\widehat\tau-\rho,\widehat\tau+\rho]\cap[0,1]$, where $\rho=(e_n+\zeta)/(2|\widehat g_E|)$, is a recovery interval when the gain is bounded away from zero. Exact calibration has $\zeta=0$. At $\tau=1/2$, a nonzero known gain identifies the zero population mean uniquely.

For joint enclosures $\mu\in\mathcal I_m$ and $g_E(t)\in\mathcal I_g$ with coverage at least $1-\xi$, the more general confidence set is
\begin{equation}
\mathcal C_\tau=\{u\in[0,1]:\exists v\in\mathcal I_g,
\ (1-2u)v\in\mathcal I_m\}.
\label{eq:jointset}
\end{equation}
This applies the rectangle construction for ratios of von Luxburg and Franz~\cite{vonluxburg2009} to the constrained preparation family. It admits either gain sign and up to two components. If both intervals contain zero, it equals $[0,1]$. Section~\ref{app:gain} gives the formulas and their calibration assumptions.

\section{Gain uncertainty and reconstructed laws}
\label{app:gain}
Fix the ring size, time, and one actual generator common to calibration and unknown preparations. Write $\chi=1-2\tau\in[-1,1]$ and abbreviate $g_E(t)$ by $g_E$. Then $\mu=g_E\chi$ and $S=\chi/3$.

\subsection{Joint intervals and either gain sign}
The rectangle construction and its union-bound coverage follow von Luxburg and Franz~\cite{vonluxburg2009}, Section~4, Construction~3 and Theorem~6. Let $\mathcal I_m=[\mu_-,\mu_+]$ and $\mathcal I_g=[\gamma_-,\gamma_+]$ be valid joint enclosures, optionally intersected with $[-1,1]$. On their coverage event,
\begin{equation}
\chi\in\mathcal Z:=\{v\in[-1,1]:\gamma v\in\mathcal I_m
\text{ for some }\gamma\in\mathcal I_g\}.
\label{eq:Zset}
\end{equation}
Consequently $\mathcal C_\tau=(1-\mathcal Z)/2$ and $\mathcal C_S=\mathcal Z/3$ are valid sets. If $0\notin\mathcal I_g$, continuity on the rectangle gives
\begin{equation}
\mathcal Z=
\left[
\min_{x\in\{\mu_-,\mu_+\},\,y\in\{\gamma_-,\gamma_+\}}\frac xy,
\max_{x\in\{\mu_-,\mu_+\},\,y\in\{\gamma_-,\gamma_+\}}\frac xy
\right]\cap[-1,1].
\label{eq:ratiointerval}
\end{equation}
For a gain interval containing zero, feasibility can be checked directly: on $v\in[0,1]$, require $v\gamma_-\le\mu_+$ and $v\gamma_+\ge\mu_-$; on $v\in[-1,0]$, require $v\gamma_+\le\mu_+$ and $v\gamma_-\ge\mu_-$. Each branch is an intersection of linear half-intervals, so the result contains at most two closed intervals. If $0\in\mathcal I_g\cap\mathcal I_m$, choosing $\gamma=0$ makes every $v$ feasible. If only the gain interval contains zero, the resulting set can be informative and disconnected. An empty set signals inconsistency between the enclosures and the assumed model on their asserted coverage event.

For a simple error bound, suppose $|\mu-\widehat\mu|\le e_m$ and $|g_E-\widehat g_E|\le e_g$, with $\widehat g_E\ne0$. The estimator in Eq.~\eqref{eq:tauestimator} satisfies
\begin{equation}
|\widehat\tau-\tau|
\le\min\left\{1,\frac{e_m+e_g}{2|\widehat g_E|}\right\}.
\label{eq:gainpointbound}
\end{equation}
Indeed $\widehat\mu-\widehat g_E\chi=(\widehat\mu-\mu)+(g_E-\widehat g_E)\chi$ and $|\chi|\le1$. A bound $|\widehat g_E|>e_g$ establishes a nonzero gain with known sign. The set in Eq.~\eqref{eq:Zset} also covers gain intervals crossing zero.

\subsection{Sampling and calibration coverage}
For $n$ independent ideal readings in $[-1,1]$ with per-reading recording error at most $\eta_m$, Hoeffding gives radius
\begin{equation}
e_m=\eta_m+\sqrt{\frac{2\log(2/\xi_m)}{n}}.
\label{eq:em}
\end{equation}
For $n_g$ independent ideal extremal-calibration preparations under the same generator, use
\begin{equation}
e_g=\eta_g+\sqrt{\frac{2\log(2/\xi_g)}{n_g}}+e_{\mathrm{sys}}.
\label{eq:ea}
\end{equation}
Here $e_{\mathrm{sys}}$ is a separately justified bound on the difference between the calibration mean and the required gain. Absolute recording errors may be correlated or adversarial. A union bound gives joint coverage at least $1-\xi_m-\xi_g$; independence is required within each preparation ensemble, while the two resulting estimates may be dependent. Additional probabilistic calibration bounds contribute their own failure probabilities. Fix the times, sample sizes, and analysis rule in advance, or use valid simultaneous or sequential coverage.

An imperfect calibration source $(1-p)\nu_++p\nu_-$ has mean $c=(1-2p)g_E$. If $0\le p\le p_{\max}<1/2$ and $c\in\mathcal I_c$, the interval hull of $\mathcal I_c/[1-2p_{\max},1]$ is a gain enclosure. It may be intersected with a theoretical enclosure using the corresponding joint coverage. Separation of $p$ from $1/2$ is needed for this conversion to establish a nonzero gain. Rate drift between calibration and target preparations must be covered by $e_{\mathrm{sys}}$ or an explicit joint model.

\subsection{Analytic and numerical gain bounds}
For spatially uniform dynamics in the main article's relative-rate box, Eq.~(\mainref{eq:ratebox}), define
\[
K_-=(1-r)(1-3r),\qquad K_+=(1+r)(1+3r).
\]
For $0\le r<1/3$, one has $K_-\le D(2D-G_a)\le K_+$. The quantity is decreasing in $G_a$ and increasing in $D$ throughout this box because $4D-G_a\ge3-5r>0$. Taylor's formula and the main article's Eq.~(\mainref{eq:C3}) give the two-sided enclosure
\begin{equation}
\mathcal I_{g,\mathrm{th}}(t)=
\left[\frac{K_-t^2-C_3(r)t^3}{6},
\frac{K_+t^2+C_3(r)t^3}{6}\right]\cap[-1,1].
\label{eq:analyticgain}
\end{equation}
It holds uniformly over the specified even-ring family. At nominal rates and the time $t_*$ in the main article's Eq.~(\mainref{eq:nominalbest}),
\begin{equation}
\mathcal I_{g,\mathrm{th}}(t_*)=[\ell_0,5\ell_0].
\label{eq:nominalgain}
\end{equation}
As an algebraic illustration, $\mathcal I_m=[2\ell_0,3\ell_0]$ and this gain interval yield $\tau\in[0,3/10]$.

A numerical estimate $\widehat g_E$ with a rigorous absolute error $e_{\mathrm{num}}$ gives $\mathcal I_g=[\widehat g_E-e_{\mathrm{num}},\widehat g_E+e_{\mathrm{num}}]$. For example, a differentiable approximate backward solution $\widehat u(s)$ with bounded residual $\mathcal R(s)=\widehat u'(s)-B_\theta\widehat u(s)$ satisfies
\begin{equation}
|g_E(t)-\nu_+\widehat u(t)|
\le\norm{q_j-\widehat u(0)}
+\int_0^t\norm{\mathcal R(s)}\dd s.
\label{eq:residualgain}
\end{equation}
A numerical enclosure includes arithmetic in the retained terms and final expectation. For positive uniformization, the omitted Poisson mass bounds truncation because $|q_j|\le1$. The main article, Appendix~\mainref{app:fixed-time-certificate}, supplies the integer certificate for the ten-site gain at $T=0.7$.

\subsection{Propagation to preparation and future laws}
If $|\widehat\tau-\tau|\le e_\tau$, each of the six preparation weights has error at most $e_\tau/3$, and $|\widehat S-S|\le2e_\tau/3$. The disjoint supports of the extremal preparations give
\begin{equation}
\|\nu_{\widehat\tau}-\nu_\tau\|_{\mathrm{TV}}
=|\widehat\tau-\tau|.
\label{eq:preparationTV}
\end{equation}
Any known Markov transition kernel, including one producing an entire future observation path, contracts this distance. The future-law error is therefore at most $e_\tau$; the expectation error for a bounded observable is at most its range width times $e_\tau$.

With unknown rates, a single edge mean gives the product $g_E\chi$. Different admissible nonzero gains and different preparations can give the same product when the resulting $\chi$ lies in $[-1,1]$. At $\tau=1/2$ the mean is zero for every admissible rate vector. Gain calibration resolves the preparation parameter, while prediction of general future laws additionally requires the transition kernel.

\clearpage
\endgroup

\clearpage\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.24705790}.\end{document}